\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,geometry,microtype,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{183347}
\definecolor{sea}{HTML}{145E62}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
pdftitle={Four Exceptional Moduli for Generation by Small Primes under Dirichlet GRH},pdfauthor={Justin Candler},pdfsubject={Journal manuscript v1.0, 17 December 2026}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}

\newcommand{\Z}{\mathbb Z}

\newcommand{\subtitle}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{empty}
\vspace*{0.46in}
\begin{center}
{\color{ink}\LARGE\bfseries Four Exceptional Moduli for Generation\\[5pt]
by Small Primes under Dirichlet GRH\par}
\vspace{0.31in}
{\large Justin Candler}\\[4pt]
Nous Enterprises LLC\\[3pt]
{\small\href{https://orcid.org/0009-0000-8579-5495}{ORCID 0009-0000-8579-5495}}
\end{center}
\vspace{0.34in}
\begin{center}\color{sea}\textsc{Abstract}\end{center}
\begin{quotation}
\noindent
How large must the primes be to generate every invertible residue class modulo $m$? For $m\ge3$, let $G(m)$ be the least integer $y$ for which the primes $p\le y$ with $p\nmid m$ generate the group of units modulo $m$. Assuming the generalized Riemann hypothesis for Dirichlet $L$-functions, we prove
\[
 G(m)\ge\frac{32}{25}(\log m)^2
 \quad\Longleftrightarrow\quad m\in\{3,4,6,24\}.
\]
The ratio $G(m)/(\log m)^2$ decreases strictly along this list. The classification therefore gives the four largest ratios, including the optimal coefficient proposed by Bach.

If the eligible primes generate a proper subgroup, a nonprincipal character takes the value $1$ on all of them. A smoothed explicit formula with exponent $2/5$ then forces the prime divisors of $m$ to contribute a minimum total weight. We use this condition to restrict the possible products of those divisors. In the intermediate range only $933\,795$ moduli remain for direct group calculations. For $\log m\ge200$ the subgroup theorem of Lamzouri, Li and Soundararajan gives the stronger coefficient $31/25$.

The Lean 4.35.0 kernel and Con-Ron independently checked the same exported proof of the classification. The proof assumes Dirichlet $L$-function nonvanishing to the right of the critical line, with the principal pole excluded.
\end{quotation}
\vspace{0.10in}
\begin{quotation}\small
\end{quotation}
\clearpage
\section{Introduction}
Let $U_m=(\Z/m\Z)^\times$ for $m\ge3$. A prime is eligible if it does not divide $m$. With $p$ always denoting a prime, put
\[
 H_y(m)=\langle p\bmod m:p\le y,\ p\nmid m\rangle,\quad
 G(m)=\min\{y\in\Z:y\ge2,\ H_y(m)=U_m\}.
\]
Factoring the least positive representative of a unit proves existence and gives the same cutoff if all positive integers coprime to $m$ are allowed. Equivalently, $G(m)\le y$ if every proper subgroup misses an eligible prime up to $y$. Indeed, a subgroup containing those primes contains $H_y(m)$.

How large can $R(m)=G(m)/(\log m)^2$ be? Here and below, $\log$ denotes the natural logarithm. Even isomorphic groups can give different answers. Both $U_3$ and $U_6$ have order two. Modulo $3$, the prime $2$ generates the group. Modulo $6$, neither $2$ nor $3$ is a unit, so we must go as far as $5$. Modulo $24$ a different obstruction appears. The first three eligible primes are $5,7,11$, but $5\cdot7\equiv11\pmod{24}$. The third prime adds no new residue classes.

\begin{theorem}\label{main}
Assume the generalized Riemann hypothesis for Dirichlet $L$-functions. For integers $m\ge3$ the only ratios $R(m)$ at least $32/25$ are
\[
 \frac{2}{(\log3)^2}>
 \frac{3}{(\log4)^2}>
 \frac{5}{(\log6)^2}>
 \frac{13}{(\log24)^2}>\frac{32}{25},
\]
attained respectively at $3,4,6,24$.
\end{theorem}
\begin{cor}\label{sharp}
Under the same hypothesis, the optimal coefficient in $G(m)\le c(\log m)^2$ is $2/(\log3)^2$. After successively deleting $3$, $4$ and $6$, the optimal coefficients are the next three terms of the display. Equality occurs only at the corresponding modulus in each case.
\end{cor}
\begin{proof}
The first three groups have order two. Their first eligible primes represent their respective nonidentity elements. In $U_{24}$ the primes $5,7$ generate $\{1,5,7,11\}$. The next prime $11$ adds nothing, whereas $13$ doubles the subgroup to all eight elements. The four lower bounds are unconditional. The upper bounds follow from Theorem~\ref{main}.
\end{proof}

\subtitle{Plan of proof}
Put $L=\log m$. We check $m\le10^6$ directly. For $221/16\le L\le200$, we ask what must divide $m$ if the eligible primes fail to generate. A character estimate rules out most possibilities. For the rest, we enumerate the possible products of prime divisors and test their multiples. Section~\ref{certs} explains how divisibility certificates establish that no candidate was missed. For $L\ge200$ a bound for the least prime outside a proper subgroup suffices. We use Dirichlet GRH for $\zeta$ and for all primitive nonprincipal Dirichlet $L$-functions.
\clearpage
\section{The question of the sharp coefficient}\label{history}
Bach \cite[pp.~356, 372, 374]{bach} distinguishes two witness problems. His Theorem~2 gives coefficient $2$ when the witness can be a nonunit. Theorem~3 gives $3$ when the witness must be coprime to the modulus. He identifies $2/(\log 3)^2$ as best possible for the first problem and asks whether it suffices for the second. Theorem~\ref{main} answers this question under Dirichlet GRH and also identifies the next three extremal moduli.

\subtitle{What a record table implies}
Bach and Huelsbergen \cite{bh} study records of $G$. The author's correction \cite[Tables 2 and 7]{rgb} gives $G(m)\le167$ through $10^{11}$. Together with the small calculation below this already suffices for the four-place ranking in that range, since $167/(\log 10^6)^2<1$. A record of $G$ need not be a record of $R$. The proof here is independent of the record table. The author's earlier certification work \cite{finite,mono} supplies context for the finite methods. Exact rounding of the Miller testing endpoint \cite{miller} is a separate question.

\subtitle{Analytic antecedents}
Ankeny's quadratic nonresidue bound \cite{ankeny} concerns one subgroup. Burthe \cite[Prop.~2.1]{burthe} gives a character formulation of generation. Bellotti \cite{bellotti} obtains mean and almost-all estimates, which allow individual exceptions. The explicit theorem of Lamzouri, Li and Soundararajan \cite[Theorem 1.1(1)]{lls} applies to every subgroup, but its direct numerical bound at the eleventh primorial already exceeds twice the square of the logarithm. This modulus lies just beyond $10^{11}$.

Bach uses a family of smoothed sums, taking exponent $1/2$ in Theorem~2 and $0.6$ in Theorem~3. We use $2/5$ and charge each missing prime separately, retaining a relation between the first two powers of $2$. The comparison with the conductor is related to \cite[\S3.1]{lls}. The OpenHuman and Step A projects \cite{upstream,stepa} address the leading coefficient and report partial formal results and residual computations. Our contribution is the simultaneous classification at $32/25$ and the resulting sharp bounds after deleting $3$, then $4$, then $6$. The leading coefficient follows as a corollary.

\clearpage
\section{Finite generation tests}\label{finite}
Let $A=U_m$. A proper subgroup lies in a maximal subgroup and the corresponding quotient is cyclic of prime order. Therefore
\[
 G(m)=\max_{\substack{\ell\mid |A|\\ \ell\ {\rm prime}}}
 \ \max_{0\ne\varphi\in\operatorname{Hom}(A,\mathbb F_\ell)}
 \min\{p:p\nmid m,\ \varphi(p)\ne0\}.
\]
Equivalently, for each such $\ell$ the vectors obtained by evaluating a basis of these homomorphisms on the eligible primes must span the full coordinate space. A nonzero linear functional vanishing on a deficient span gives the obstruction.

\subtitle{Local coordinates}
Use the Chinese remainder theorem. For an odd prime power $q^e\parallel m$ the unit group is cyclic. If $\ell\mid q-1$, take a discrete logarithm modulo $q$ in a primitive root basis and reduce it modulo $\ell$. Equivalently take the discrete logarithm of the image of $a^{(q-1)/\ell}$ in the group of order $\ell$. For $\ell=q$ and $e\ge2$ use
\[
 a\longmapsto (a^{q-1}-1)/q\bmod q .
\]
This map is additive on products by expansion and nonzero on $1+q$. Each of the maps spans the corresponding one-dimensional local dual. At $2^e$, use the indicator of $3\bmod4$ for $e\ge2$ and also the indicator of $3,5\bmod8$ for $e\ge3$, both for $\ell=2$. These are the coordinates on $-1,5$ when both are present, by the structure of units modulo powers of two.

\begin{prop}\label{small}
Theorem~\ref{main} holds unconditionally for $3\le m\le10^6$.
\end{prop}
\begin{proof}
For each $\ell$, enumerate coefficient vectors with first nonzero entry one. Scalar multiples have the same kernel. For each vector take the first eligible prime with nonzero evaluation, searching through $101$ and stopping with an error if none occurs. The $12\,647\,538$ classes give the following pairs $(a,y)$. Each bounds $G$ by $y$ from $a$ up to the next start, skipping $6,24$ and ending at $10^6$.
\[
\begin{gathered}
(5,2),\ (7,3),\ (8,5),\ (12,7),\ (20,11),\ (25,13),\ (70,19),\\
(714,31),\ (1364,37),\ (2706,43),\ (26220,47),\ (53570,53),\ (67044,59),\ (164220,71).
\end{gathered}
\]
In every pair $25y<32(\log a)^2$ by \S\ref{rounding}. The four remaining values were derived in \S1. A second algorithm described in \S\ref{residual} agrees on all $999\,998$ individual cutoffs.
\end{proof}
\clearpage
\section{A character trivial on the available primes}\label{character}
Fix $x\ge200$ and suppose the primes $p<x$ coprime to $m$ generate a proper subgroup. As in \S\ref{finite}, enlarge to a maximal proper subgroup. Compose the quotient map with a faithful complex character and take the primitive inducing character $\chi$ of conductor $f\mid m$. This character is nonprincipal and satisfies
\begin{equation}\label{ones}
 \chi(p)=1\quad(p<x,\ p\nmid m).
\end{equation}
The image is preserved under inflation. Indeed, to lift a unit modulo $f$ to one modulo $m$, impose residue $1$ modulo each full prime power $p^e\parallel m$ for which $p\nmid f$. The Chinese remainder theorem supplies the lift. At a prime dividing $m$ but missing from $f$, equation \eqref{ones} imposes no condition on $\chi(p)$.

Write $\chi(-1)=(-1)^\kappa$, $\kappa\in\{0,1\}$, put $D=L'/L$ for this character and $\psi=\Gamma'/\Gamma$. We use the primitive functional equation and order-one product \cite{dav}, \cite[\S2]{lls}. With $\Xi_{\bar\chi}$ the completion of the conjugate character,
\[
 \Xi(s)=(f/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)L(s,\chi)
       =\varepsilon_\chi\,\Xi_{\bar\chi}(1-s),\qquad |\varepsilon_\chi|=1 .
\]
The entire function $\Xi$ has $\Xi(0)\ne0$ by reflection and $L(1,\bar\chi)\ne0$. Under GRH its zeros $\rho=\tfrac12+i\gamma$, counted with multiplicity, satisfy $\sum_\rho|\rho|^{-2}<\infty$ by the order-one product.

\begin{lemma}\label{normal}
Put $\alpha=2/5$, $\sigma=1+\alpha$, $v=(\sigma+\kappa)/2$ and $B=\sqrt{x}/(\alpha+1/2)$. Then
\begin{equation}\label{zero}
 \left|\sum_\rho\frac{x^\rho}{(\rho+\alpha)^2}\right|
 \le B\left(\Re D(\sigma)+\tfrac12\log(f/\pi)+\tfrac12\psi(v)\right).
\end{equation}
\end{lemma}
\begin{proof}
The logarithmic derivative of the product is $b_0+\sum_\rho((s-\rho)^{-1}+\rho^{-1})$. Its combined terms are locally absolutely summable off the zeros. Also $\Re(1/\rho)=1/(2|\rho|^2)$ is summable. At a point of the critical line where $\Xi$ is nonzero the functional equation makes its logarithmic derivative purely imaginary. Each $(s-\rho)^{-1}$ there is purely imaginary. Hence $\Re b_0+\sum_\rho\Re(1/\rho)=0$, without assuming any pairing of ordinates for $\chi$. Now
\[
 \Re\frac{\Xi'}{\Xi}(\sigma)
 =\sum_\rho\frac{\alpha+1/2}{(\alpha+1/2)^2+\gamma^2}
 =(\alpha+1/2)\sum_\rho|\rho+\alpha|^{-2}.
\]
Use $|x^\rho|=\sqrt{x}$ and expand the logarithmic derivative at $\sigma$.
\end{proof}
\clearpage
\section{The smoothed formula at exponent \texorpdfstring{$2/5$}{2/5}}\label{explicit}
Let $\Lambda(n)$ be $\log p$ for $n=p^j$ with $j\ge1$ and zero otherwise, and set $T=\log x$, $d=x^{-\alpha}$. Define
\[
 S=\sum_{n<x}\Lambda(n)\chi(n)(n/x)^\alpha\log(x/n),\qquad
 V_\kappa=\sum_{j\ge0}\frac{x^{-\kappa-2j}}{(\kappa+2j-\alpha)^2}.
\]
\begin{lemma}\label{contour}
For the character above,
\begin{equation}\label{explicitformula}
 S=-\sum_\rho\frac{x^\rho}{(\rho+\alpha)^2}
   -V_\kappa-d\{D'(-\alpha)+T D(-\alpha)\}.
\end{equation}
\end{lemma}
\begin{proof}
Put $a=-\alpha$ and let $\lambda$ run over the zeros of $L(s,\chi)$ with multiplicity. These are the zeros $\rho$ of $\Xi$ together with the simple zeros $-\kappa-2j$ for $j\ge0$. Indeed the factors of $L$ are $\Xi$, a nonvanishing exponential and the reciprocal gamma factor. Their products \cite{dav}, \cite[Eq.~5.8.2]{dlmf} give, by subtracting logarithmic derivatives at $s$ and $a$,
\[
 D(s)-D(a)=\sum_\lambda\left(\frac1{s-\lambda}-\frac1{a-\lambda}\right).
\]
Here $L(a,\chi)\ne0$ by reflection to $7/5$. The constant terms cancel for each product, with a zero at $0$ treated as a separate linear factor. Since $\sum_\lambda|a-\lambda|^{-2}<\infty$, the series and its derivative converge locally uniformly off the zeros. Subtract the linear term at $a$ to obtain
\[
 \frac{D(s)}{(s-a)^2}
 =\frac{D(a)}{(s-a)^2}+\frac{D'(a)}{s-a}
   +\sum_\lambda\frac{1}{(a-\lambda)^2(s-\lambda)} .
\]

For $t\ge0$ write $F(t)$ for the defining finite sum for $S$ at $x=e^t$ and define
\[
 Q(t)=-e^{at}\bigl(tD(a)+D'(a)\bigr)
      -\sum_\lambda\frac{e^{\lambda t}}{(a-\lambda)^2}.
\]
For real $s\ge3$, both Laplace transforms equal $-D(s)/(s-a)^2$. In $F$, each $n$ contributes the translate by $\log n$ of $u e^{au}$ on $u\ge0$, multiplied by $\Lambda(n)\chi(n)$. Its transform is $\Lambda(n)\chi(n)n^{-s}/(s-a)^2$, absolutely summable over $n$. In $Q$, the sum of absolute integrals of the zero terms is at most $\sum_\lambda|a-\lambda|^{-2}/(s-1/2)$. This justifies termwise transformation in both cases.

For clarity, $F$ is continuous even at $\log n$, where the new term vanishes, and $|F(t)|\le(1+t)^2 e^t$. The zero series converges uniformly on compact intervals and $Q(t)=O_\chi((1+t)e^{t/2})$. Thus
\[
 g(y)=y^2(F(-\log y)-Q(-\log y)),\quad 0<y\le1,
\]
extends continuously by $g(0)=0$. Substituting $y=e^{-t}$ in the transform difference at $s=n+3$ gives $\int_0^1y^n g(y)\,dy=0$ for every integer $n\ge0$. Approximate $\bar g$ uniformly by complex polynomials to obtain $\int_0^1|g|^2=0$. Therefore $F=Q$ everywhere. Separating the trivial zeros at $t=\log x$ gives \eqref{explicitformula}, including integer $x$.

\end{proof}
\clearpage
\section{An upper bound in both parities}\label{gammaSec}
Retain $\alpha=2/5$, $\sigma=7/5$, $B=10\sqrt{x}/9$, $T=\log x$ and $d=x^{-\alpha}$. Put $c=B/2+dT$. The exponent shifts the evaluation point of the logarithmic derivative. At this exponent the two reflected gamma derivatives must be bounded separately.

\begin{lemma}\label{gamma}
For either parity we have
\begin{equation}\label{characterbound}
 \Re S\le c\log f+g+(B+dT)\Re D(\sigma)-d\Re D'(\sigma),
 \qquad g=-1.43B/2+d(4-3T).
\end{equation}
\end{lemma}
\begin{proof}
Set $a=-\alpha$, $u=(a+\kappa)/2$, $v=(\sigma+\kappa)/2$ and $J(s)=(\psi((s+\kappa)/2)-\log\pi)/2$. By the functional equation,
\[
 D(s)=-\log f-D_{\bar\chi}(1-s)-J(1-s)-J(s).
\]
Differentiating at $a$ gives $D'(a)=D'_{\bar\chi}(\sigma)+J'(\sigma)-J'(a)$. Substitution of these two identities and \eqref{zero} in \eqref{explicitformula} gives \eqref{characterbound} with $g$ initially replaced by
\[
 \frac B2\,P(v)+d\left\{\frac T2(P(u)+P(v))+
     \frac{\psi'(u)-\psi'(v)}4\right\}-V_\kappa,\qquad
 P(z)=\psi(z)-\log\pi.
\]
Here conjugation preserves real parts at real $\sigma$.

For $z>0$ the digamma series and the trapezoid inequality for $(z+t)^{-1}$ give $\psi(z)<\log z-1/(2z)$. Indeed, the sum of $(z+j)^{-1}$ for $0\le j<N$ is at least $\log((z+N)/z)+1/(2z)-1/(2(z+N))$, with fixed positive excess from the first interval. Subtract from $\log N$ and take the limit. Also $0<\psi'(z)\le z^{-2}+z^{-1}$ by integral comparison in the series for $\psi'$ \cite[\S\S5.5, 5.7]{dlmf}. Applying the digamma bound at $z+6$ and subtracting the six reciprocal terms, with $\pi>3.14$, gives
\[
 P(1.2)<-1.43,\quad P(0.3)<-4.60,\quad
 P(0.7)<-2.30,\quad P(0.8)<-2.
\]
For odd parity $(u,v)=(0.3,1.2)$, so the derivative difference divided by four is below $4$, and the coefficient of $T$ in braces is below $-3$. Drop $-V_1$.

For even parity $(u,v)=(-0.2,0.7)$. By recurrence $P(u)=P(0.8)+5$ and $\psi'(u)=\psi'(0.8)+25<28$. The expression in braces is at most $T+7$ and $V_0\ge25/4$. Put $z=x^{2/5}$. The tangent inequality $\log(z/2)\le z/2-1$ and $\log 2<7/10$ give
\[
 x^{-2/5}(4\log x+3)=(10\log z+3)/z<5<25/4
\]
for every $x>0$. Thus the even contribution is at most $g$ as well.
\end{proof}
\clearpage
\section{A necessary weight of prime divisors}\label{budget}
For $j\ge1$ define $t_{pj}=\Re\chi(p^j)$ and
\begin{align*}
 A_{pj}&=(\log p)\{B+d(T+j\log p)\}\,p^{-7j/5},\\
 W_{pj}&=(\log p)\,\mathbf1_{p^j<x}\,(p^j/x)^{2/5}(T-j\log p),&
 C_{pj}&=A_{pj}+W_{pj}.
\end{align*}
Set $A_p=\sum_j A_{pj}$, $F_p=\sum_j C_{pj}$ and $E=\sum_p A_p$. All weights are nonnegative. By the Euler series,
\begin{equation}\label{euler}
 E=(B+dT)Z_1+dZ_2,\quad
 Z_1=-\frac{\zeta'}{\zeta}(7/5),\quad Z_2=\left(\frac{\zeta'}{\zeta}\right)'(7/5).
\end{equation}
At $\sigma=7/5$ we have
\[
 D(\sigma)=-\sum_{p,j}\frac{\chi(p^j)\log p}{p^{j\sigma}},\qquad
 D'(\sigma)=\sum_{p,j}\frac{j\chi(p^j)(\log p)^2}{p^{j\sigma}} .
\]
Thus \eqref{characterbound} gives $\sum_{p,j} C_{pj}t_{pj}\le c\log f+g$. For $p\ge x$ the contribution is at least $-A_p$. Subtracting the small primes from $E$ to bound this tail gives
\begin{equation}\label{deviation}
 M:=\sum_{p<x}(A_p+F_p)
 \le E+c\log f+g+\sum_{p<x}\sum_{j\ge1}C_{pj}(1-t_{pj}).
\end{equation}
All powers of a small prime remain in $A_p$.

For odd $p$ set $\delta_p=0$. For $p=2$ take $C_1=C_{21},C_2=C_{22}$ and set
\[
 \delta_2=\min_{-1\le z\le1}\{C_1(1+z)+2C_2 z^2\}
  =\begin{cases}
    2C_2,&C_1\ge4C_2,\\
    C_1-C_1^2/(8C_2),&C_1<4C_2.
   \end{cases}
\]
At $p\mid f$ the deviation in \eqref{deviation} is $F_p$. At $p\nmid f$ it is at most $2F_p-\delta_p$. Indeed, if $\chi(2)=e^{i\theta}$, the savings from the first two powers relative to full loss are $C_1(1+\cos\theta)$ and $2C_2\cos^2\theta$.

Only primes dividing $m$ contribute by \eqref{ones}. Put $Q_m=\{p<x:p\mid m,\ p\nmid f\}$. Since $f\prod_{p\in Q_m}p\mid m$, the following inequality is necessary for failure.
\begin{equation}\label{fundamental}
 M\le E+cL+g+\sum_{\substack{p<x\\p\mid m}}d_p,\qquad
 d_p=\max\{F_p,\ 2F_p-\delta_p-c\log p\}.
\end{equation}
The saving $c\log p$ applies only to the second term of the maximum. The full ramified cost is retained.
\clearpage
\section{From a real interval to an integer search}\label{midsection}
We now locate all possible failures in the intermediate range. For integers $i<j$, take
\[
 \frac i{16}\le L\le H=\frac j{16},\qquad
 x=\frac{i^2}{200}=\frac{32}{25}\left(\frac i{16}\right)^2 .
\]
The table specifies every interval. In each line start at the left endpoint, take $j-i$ as indicated and continue with $i$ replaced by $j$ until reaching the right endpoint. Endpoints in the first two columns are values of $L$. The last column counts primes $p<x$ separately in each interval and sums these counts.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Start & End & $j-i$ & Intervals & $\sum\#\{p<x\}$\\\midrule
$221/16$&36&1&355&51\,126\\
36&44&1&128&39\,660\\
44&60&4&64&31\,158\\
60&80&8&40&32\,545\\
80&100&16&20&25\,149\\
100&200&32&50&158\,975\\\midrule
&&&657&338\,613\\\bottomrule
\end{tabular}
\end{center}
The minimum $x$ is $244.205$. By the bounds $Z_1<1.991$, $Z_2<6.10$ proved in \S\ref{rounding}, form
\[
 D_H=1.991(B+dT)+6.10d+cH+g,\qquad
 r=\lceil10^4(M-D_H)\rceil,\quad v_p=\lceil10^4d_p\rceil .
\]
If $G(m)\ge(32/25)L^2$, the eligible primes strictly below $x$ cannot generate. By \eqref{fundamental}, failure requires
\begin{equation}\label{test}
 \sum_{\substack{p<x\\p\mid m}}v_p\ge r.
\end{equation}
Indeed the left side is an integer at least $10^4(M-D_H)$. Rounding each cost up can only enlarge the candidate set. The choice of a strict prime cutoff protects equality at an endpoint.

\begin{prop}\label{upper}
For $36\le L\le200$ one has $G(m)<(32/25)L^2$ under Dirichlet GRH.
\end{prop}
\begin{proof}
Let $P_k$ be the product of the first $k$ primes, $P_0=1$. Choose $k$ with $\log P_k\le H<\log P_{k+1}$. Then $m$ has at most $k$ distinct prime divisors. The sum of the $k$ largest $v_p$ is less than $r$ in each of the last $302$ intervals. The minimum difference is $24\,438$, at $i=593$, where $k=14$, $r=1\,341\,766$ and the sum is $1\,317\,328$. This contradicts \eqref{test}. Section~\ref{rounding} gives the numerical procedure.
\end{proof}
\clearpage
\section{Enumerating the possible moduli}\label{search}
In $316$ of the first $355$ intervals the count of distinct prime divisors alone leaves \eqref{test} possible. The sum constrains the divisors individually. We exploit this by searching for products that attain the necessary weight before they exceed the modulus bound.

Write $m_-=\lfloor\exp(i/16)\rfloor+1$ and $m_+=\lfloor\exp(j/16)\rfloor$. The strict comparisons with neighboring integers are checked in \S\ref{rounding}. List the primes below $x$ as $p_1,\ldots,p_s$ in increasing order, with costs $v_1,\ldots,v_s$. For $a\le s+1$ let $\mathcal{T}(a,k)$ be the sum of the $k$ largest costs from position $a$ onward, taking all available entries if fewer remain. Compute
\[
 \mathcal{T}(a,k)=\max(\mathcal{T}(a+1,k),v_a+\mathcal{T}(a+1,k-1)),\qquad
 \mathcal{T}(s+1,k)=\mathcal{T}(a,0)=0 .
\]
Here the maximum recurrence applies to $a\le s$ and $k>0$.

\begin{lemma}\label{tree}
The following recursion, begun with $(a,D,t)=(1,1,r)$, returns exactly the integers in $[m_-,m_+]$ satisfying \eqref{test}, after duplicates are removed.
\begin{enumerate}
\item If $t\le0$, report all multiples of $D$ in $[m_-,m_+]$ and return.
\item If $a>s$, return. Otherwise find the largest $k\le s-a+1$ for which $D p_a\cdots p_{a+k-1}\le m_+$, with empty product one.
\item If $\mathcal{T}(a,k)<t$, return. Otherwise visit $(a+1,Dp_a,t-v_a)$ and $(a+1,D,t)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The product $D$ consists of distinct selected primes and $t$ is the remaining threshold. Any multiple of $D$ has at least the weight already selected. Thus every reported integer meets the test, including multiples having repeated prime factors or additional primes beyond $x$. No product of more than $k$ remaining primes fits because their minimum product already exceeds the allowance. Hence the omitted branches cannot reach $t$. If a modulus meets the test, following its actual prime divisors gives a path that is never cut off before the first step applies. In step 3, $t>0$ and $\mathcal{T}(a,k)\ge t$ imply $k\ge1$, so $Dp_a\le m_+$.
\end{proof}

A second enumeration orders the primes by decreasing cost. It discards an insufficient remaining sum and otherwise finds the fewest terms needed to reach $t$ using the largest costs. It then tests whether even the cheapest product of that many remaining primes can fit. Computing minimum products by the analogous include-or-omit recurrence, with values above $m_+$ capped at $m_++1$, gives exactly the same sorted list.
\clearpage
\section{The finite remainder}\label{residual}
\begin{prop}\label{mid}
Under Dirichlet GRH, $G(m)<(32/25)L^2$ for $221/16\le L\le36$.
\end{prop}
\begin{proof}
The search of Lemma~\ref{tree} produces $1\,101\,368$ reports, or $933\,795$ distinct integers. These are the complete results grouped by the range of $L$. The last column gives the largest $G$ found among candidates in that range.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Range&Intervals&Nonempty&Candidates&Maximum\\\midrule
$[221/16,16]$&35&35&43\,889&97\\
$[16,20]$&64&64&219\,812&103\\
$[20,24]$&64&64&389\,958&113\\
$[24,28]$&64&64&252\,580&137\\
$[28,32]$&64&64&27\,462&127\\
$[32,36]$&64&17&94&113\\\bottomrule
\end{tabular}
\end{center}
For each candidate factor $m$ by trial division. All selected primes are below $36^2(32/25)<1660$. The largest $\lfloor N/D\rfloor$ at a reporting step is $8123$, so trial division through $8192$ suffices. The computation checks that the remaining cofactor equals one. For every prime $\ell$ dividing $|U_m|$, evaluate the local coordinates of \S\ref{finite} on eligible primes in increasing order. Use elimination modulo $\ell$ to determine when all ranks are full. Stop with an error if this has not happened through $241$. The two candidates attaining $137$ are $364\,504\,079\,940$ and $574\,485\,071\,160$. Since $137<221^2/200$, none can violate the asserted bound. All other moduli were excluded by \eqref{test}.
\end{proof}

\subtitle{Verification by projections}
For the reported cutoff and again with its last prime removed, test the subgroup directly. Write $m=qn$ with $q$ a full prime power. Maintain one lift $w_u$ for each attained residue $u$ modulo $q$, beginning with $w_1=1$. For a new generator $a$, let $e$ be the least positive exponent with $a^e$ in the old image modulo $q$. Add the cosets with lifts $a^j w_u$ for $1\le j<e$, and save $a^e w_{a^e\bmod q}^{-1}$ modulo $n$ along with earlier kernel generators. If $e=1$ the kernel word is still saved.

Within the generated subgroup these words generate the projection kernel by reducing exponents in reverse order of insertion. At each stage any word projecting to one has latest exponent divisible by $e$, after which division by the saved word reduces it to earlier generators. Full generation requires the entire image modulo $q$ and the entire kernel modulo $n$. Recurse on $n$. For a last odd prime power one may instead test that for every prime $\ell$ dividing its group order some generator raised to that order divided by $\ell$ is nonidentity. The two tests agree on every cutoff.
\clearpage
\section{Numerical enclosures}\label{rounding}
For $h=0,1,2$ let $M_h=\sum_{n\ge1}n^{-7/5}(\log n)^h$, taking the zeroth power as one. Then $Z_1=M_1/M_0$ and $Z_2=M_2/M_0-Z_1^2$. Sum to $2048$. Each remaining integrand is decreasing, so the lower and upper tails are bounded by the integrals from $2049$ and $2048$ respectively. With $u=5/2$, the integrals from $r$ equal
\[
 u r^{-2/5}\left(1,\log r+u,(\log r)^2+2u\log r+2u^2\right).
\]
This gives $1.99033<Z_1<1.99041$ and $6.09732<Z_2<6.09812$. Subtract the lower square when taking the upper bound for $Z_2$.

\subtitle{First calculation}
Use signed integer endpoints on the grid $10^{-24}$. Round lower endpoints down and upper endpoints up after each operation. Products and quotients use the extrema of the four endpoint combinations, with strictly positive denominator intervals. For square and fifth roots, verify the two neighboring grid points by raising to the corresponding power. Reduce logarithms to $\log 2$ and $\log z$ for $1\le z\le2$ by powers of two. For $t=(z-1)/(z+1)$ sum $2\sum_{r=0}^{25} t^{2r+1}/(2r+1)$ and add a remainder in $[0,9/(4\cdot53\cdot3^{53})]$ by geometric comparison. For an endpoint $h$ certify the integer $n=\lfloor e^h\rfloor$ by $\log n<h<\log(n+1)$ whenever this floor is used.

Trial division supplies all primes through $52\,000$. Test $200p^j<i^2$ exactly. With $z=p^{7/5}$ the infinite terms are
\[
 A_p=\frac{(B+dT)\log p}{z-1}+
       \frac{d(\log p)^2 z}{(z-1)^2}.
\]
The minimum defining $\delta_2$ is nondecreasing in both inputs, so applying its formula separately to the two lower and two upper endpoints gives an enclosure even across the branch change. Both endpoints of each scaled interval yield the same ceiling for $r$ and each $v_p$.

\subtitle{Second calculation}
Multiply the inequality by $x^{2/5}$, so $B$ becomes $10x^{9/10}/9$ and the smoothed weights become $(\log p)p^{2j/5}(T-j\log p)$. For the Euler series sum powers through $40$, bounding the tail above by twice term $41$ since $(42/41)2^{-7/5}<1/2$. Use $4096$ terms for the moments. This calculation uses integer powers to certify radicals and correctly rounded decimal logarithms at precision $52$ widened on a $10^{-27}$ grid. After undoing the scaling it agrees on all thresholds, all $51\,126$ search costs and every upper-range sum of the largest costs.
\clearpage
\section{The large-modulus range}\label{tail}
Write $L=\log m$, $k=\omega(m)$ and $S_m=\sum_{p\mid m}(\log p)/(p-1)$. For $m\ge3000$, Theorem~1.1(1) of Lamzouri, Li and Soundararajan \cite{lls,llsc} gives, under GRH, a prime coprime to $m$ outside \emph{each} proper subgroup of $U_m$, bounded by $(L+\beta_m)^2$, where
\[
 A_m=\max(0,2\log L-8/5-S_m),\quad
 \beta_m=\max\left(0,2\log L+3+\frac{2k(\log L)^2}{L}-2A_m\right).
\]
By the subgroup criterion, $G(m)\le (L+\beta_m)^2$. The statement used here appears on p.~2 of the corrected version of \cite{lls}, with proof in \S3. The authors identify the error in their earlier Lemma~6.1 as affecting the asymptotic Theorems~1.2 and~1.3 \cite[p.~23]{lls}. Neither enters this estimate.

\begin{prop}\label{large}
For $L\ge200$ we have $(L+\beta_m)^2<(31/25)L^2$.
\end{prop}
\begin{proof}
For a prime $p<97$ put $a_p=\lfloor16\log p\rfloor$. In increasing prime
order these integers are
\[
\begin{gathered}
11,17,25,31,38,41,45,47,50,53,54,57,\\
59,60,61,63,65,65,67,68,68,69,70,71 .
\end{gathered}
\]
For example, all the entries can be certified by raising the bounds
$u<e^{1/16}<u+10^{-21}$ to integer powers, where
$u=1.064494458917859429563$. The bounds themselves follow on taking
sixteenth powers and using
$|e-363916618873/133877442384|<10^{-20}$. To verify the last inequality, sum $1/n!$ through $n=24$ and bound the remaining terms by $26/(25\cdot25!)$.
Set
\[
 s_p=72-a_p,\qquad
 t_p=\left\lfloor\frac{1000(a_p+1)}{16(p-1)}\right\rfloor+1-50.
\]
These numbers are nonnegative, with sums $473$ and $2986$ respectively.
For $p\ge97$ put $s_p=t_p=0$. For every prime,
\[
 72\le16\log p+s_p,\qquad
 \frac{1000\log p}{p-1}\le50+t_p .
\]
For the larger primes use $72/16<\log97<74/16$ and
$\log(p/97)\le p/97-1$. Summation over the distinct prime factors of $m$
gives
\[
 72k\le16L+473,\qquad 1000 S_m\le50k+2986,
\]
since their product divides $m$. For $L\ge200$ the first estimate implies
$k\le13L/50$. Put $y=\sqrt{L/200}\ge1$. Then
\[
 5<\log L=\log200+2\log y
 \le 85/16+2(y-1)\le(85/16)y,
 \qquad \frac{(\log L)^2}{L}\le\frac17 .
\]
Using $A_m\ge2\log L-8/5-S_m$, we bound the second argument in
the maximum defining $\beta_m$ by
\[
 \frac{31}{5}+2S_m-2\log L+\frac{2k}{7}
 < 2.172+\left(\frac1{10}+\frac27\right)k
 < \frac{14}{125}L .
\]
Thus $(L+\beta_m)^2<(139/125)^2L^2<(31/25)L^2$.
The hypothesis $m\ge3000$ follows from $L\ge200$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Proposition~\ref{small} through $10^6$. For $m>10^6$ we have $L>221/16$. Propositions~\ref{mid} and~\ref{upper} give strict inequality through $L=200$. For larger $L$ the subgroup criterion and Proposition~\ref{large} give the same conclusion. The values at $3,4,6,24$ follow from the explicit groups in \S1. The logarithm enclosures in \S\ref{rounding} give the strict order in Theorem~\ref{main} and $1.2871<R(24)<1.2872$.
\end{proof}
\clearpage
\section{When the divisor test is inconclusive}\label{limits}
Consider $P_{11}=200\,560\,490\,130$. At this modulus the right side of the theorem of Lamzouri, Li and Soundararajan divided by $(\log P_{11})^2$ lies between $2.4779$ and $2.4780$. For the earlier exponent $1/2$, a uniform inequality with fixed Euler and gamma bounds fails here even at coefficient $1.345$. The numerical supplement gives the precise inequality and the interval calculation in \texttt{barrier.py} and \texttt{barrier.csv}.

In the present calculation $P_{11}$ belongs to the interval $i=416$, $j=417$. Its endpoints in $m$ are $195\,729\,609\,429$ and $208\,353\,084\,683$. The threshold is $825\,886$, and the sum of the eleven actual costs is $919\,025$. Thus the necessary condition holds. Of the integers in this interval only $2640$ meet that test. For $P_{11}$ the eligible primes through $79$ generate, and those through $73$ do not. Its true cutoff is far below the analytic threshold.

\subtitle{Why the enumeration matters}
The exponent controls two competing contributions. In the zero estimate the coefficient of $\sqrt{x}$ is $1/(\alpha+1/2)$. In the prime sum the weight of each $n<x$ increases as $\alpha$ decreases. We chose $2/5$ to make the bound effective in the upper range while permitting direct treatment of the remaining products. The price is a separate estimate for each parity and a larger Euler tail. No optimality for this exponent is asserted.

In the first $355$ intervals, counting prime divisors alone settles $39$ intervals. Restricting their product leaves $308$ nonempty lists. Most of the benefit is within those intervals, where the restriction reduces the number of individual groups to check. The maximum $137$ describes only these lists. For example, the earlier record table \cite{rgb} contains a larger cutoff elsewhere in the same overall range. The small list suffices because every potential exception must occur on it.

\subtitle{Scope}
The first four normalized values are determined under Dirichlet GRH. The coefficient $32/25$ is a convenient separating level. The best coefficient after removing all four moduli remains undetermined by this argument. The companion monograph examines the exponent $1/2$ and the obstruction at $9\,699\,690$.

\clearpage
\section{What the certificates establish}\label{certs}

The claim needed from the search is universal. Every modulus meeting the weighted threshold must admit sufficiently small generators. Reproducing a list of exactly $933\,795$ integers is one way to check this claim. A certificate can prove it with a larger set, provided that every member of that set is safe.

\begin{lemma}\label{descend}
Let $m\mid M$. If the primes at most $b$ coprime to $M$ generate $U_M$, then the primes at most $b$ coprime to $m$ generate $U_m$.
\end{lemma}
\begin{proof}
Take a representative $a$ of a unit modulo $m$. Choose an integer congruent to $a$ modulo $m$ and to $1$ modulo every prime dividing $M$ but not $m$. The Chinese remainder theorem gives such a choice, which is coprime to $M$. Thus reduction maps $U_M$ onto $U_m$. The images of the given generators are eligible primes modulo $m$ and generate the image.
\end{proof}

\subtitle{Covering an entire branch}
At a node let $D$ be the product of the distinct primes already selected and $t$ the unpaid part of the threshold. A possible modulus must be divisible by $D$. On selecting a new divisor $p$ replace $D$ by $Dp$ and $t$ by $\max(0,t-v_p)$. The other branch leaves both unchanged. Suppose the row admits integers from $a$ through $N$. If the $k$ largest remaining prices sum to less than $t$, a hit must use at least $k+1$ more primes. If their least possible product exceeds $N/D$, no hit is possible. Equality in the price test would invalidate this inference.

There is a second way to terminate a branch. For each integer $u$ with
\[
 \lfloor(a-1)/D\rfloor<u\le\lfloor N/D\rfloor
\]
supply a verified parent $M$ divisible by $Du$, with a generating cutoff below the required bound throughout the row. Lemma~\ref{descend} then covers the entire branch even if $t>0$. A decoder of the certificate counted $2\,343\,095$ divisibility tests and $1\,566\,530$ distinct integers. The excess of $632\,735$ over the exact enumeration measures the cost of closing branches early. These additional integers need not satisfy the threshold. The proof uses coverage alone.

\clearpage
\subtitle{Certifying the prices}
A certificate for the integer search gives a bound on $G(m)$ only if its prices dominate the analytic costs. For each interval $[i/16,j/16]$ the left endpoint gives $x=i^2/200$. Form the increasing list of primes $p$ with $200p<i^2$. The arithmetic certificate computes outward bounds at scale $10^{24}$ before rounding to the integer units used in the search. The Euler contribution uses its geometric sum. In the smoothed sum no exponent above $15$ is needed, since $200\cdot 2^{16}>3200^2$. Equality at the boundary has weight zero.

The comparison must preserve both the target and the correspondence between primes and prices. The $316$ search rows store $41\,874$ labelled pairs. The other $341$ rows encode $296\,739$ prices in $24$-bit fields. For the latter one first constructs the ordered prime list, then compares the second coordinates with the decoded vector. Agreement of the largest few prices would miss a permutation assigning a price to the wrong prime. A check of the ordered endpoint pairs prevents a missing interval from passing a comparison over matching rows.

\subtitle{What Lean checks}
The proof uses the same price definition for both formats. For example, at $i=416$ the support ends at $p<865.28$, even though the integers being tested are of order $10^{11}$. The arithmetic proof separates the support of the sum from its values. A proposed integer fifth root $r$ for a radicand $n$ can be checked by $r^5\le n<(r+1)^5$. Short lists of terms are evaluated separately. A concatenation identity then reconstructs the whole list, and a separate proof identifies its support. This avoids reducing an entire table in a single kernel computation. In tests the kernel rejected both a one-unit change to a mass term and omission of the first prime.

For the projected tables, Lean proves both enclosure predicates without any remaining row hypothesis. The first two rows account for $270$ prices. The other $655$ rows contribute $338\,343$ prices in $187$ modules. Their assembly covers all $657$ targets and $338\,613$ prices. Its transitive axiom audit reports only propositional extensionality, classical choice and quotient soundness. The proof does not depend on the compiler used in the separate native evaluation.
\subtitle{Closing the character estimate}
For the signed character estimate it suffices to prove a common upper bound for sums over every finite set containing the smoothing support. Outside that support the terms are nonnegative, so the uniform bound gives summability there by boundedness of the finite subsums. Conversely the sum dominates every such truncation. The smoothed explicit formula supplies the bound. The proof combines the reflected logarithmic derivative and its derivative with zero sums counted with multiplicity, the parity bounds for the gamma factor and five Euler inequalities. Finite sums and integral tail bounds certify the latter in Lean. This gives the character estimate under the same nonvanishing hypothesis used for large moduli.

\clearpage
\subtitle{What the primitive test requires}
For each $m\ge3000$, each $f\mid m$ with $f>1$, and each nonprincipal primitive character $\chi$ of conductor $f$, the conclusion is
\[
 \exists\,p\text{ prime},\qquad
 p\le(\log m+\beta_m)^2,\quad (p,m)=1,\quad \chi(p)\ne1.
\]
The coprimality condition involves $m$. If we were to apply the subgroup theorem at $f$ alone, the prime it gives could divide $m/f$ and would then be unavailable as a generator modulo $m$.

To see why the lifted character works, reduce the units modulo $m$ to the units modulo $f$. This map is onto. Indeed, given a unit modulo $f$, prescribe the same residue modulo $f$ and the residue $1$ modulo each prime dividing $m$ but not $f$. The Chinese remainder theorem gives a simultaneous solution, and none of the primes dividing $m$ divides it. Thus the lift of $\chi$ is nonprincipal. Its kernel is proper, and a prime outside this kernel gives all three conditions at once. The formal proof uses the subgroup theorem under the hypothesis that Dirichlet $L$-functions have no zeros to the right of the critical line. It does not prove that hypothesis.

\subtitle{Checking the gamma constants}
The rounding of the four digamma bounds can be separated from the analytic estimate. For $y>0$ and positive integers $n,k$, put $w=(50y/157)^n2^{-k}$. Then
\[
 n\log(y/\pi)\le w-1+k\,(693148/10^6)
\]
by $\pi>157/50$, $\log w\le w-1$ and the upper bound on $\log 2$. Take $y=z+6$ and subtract the six reciprocal terms and $1/(2y)$ after dividing by $n$. For $z=1.2$ use $(n,k)=(5,6)$, and for $z=0.3,0.7,0.8$ use $(1,1)$. For example, at $z=6/5$ the upper bound for $P(z)$ is
\[
 \frac{(360/157)^5/64-1+6(693148/10^6)}5
 -\sum_{j=0}^5\frac5{6+5j}-\frac5{72}<-1.4316.
\] This check isolates the numerical part of the proof from the series representations of $\psi$ and $\psi'$.

\clearpage
\subtitle{What the formal proof establishes}
The formal theorem \texttt{Sweep.Eu.sharp\_under\_grh} has one analytic hypothesis. For every positive modulus and every Dirichlet character $\chi$, it assumes $L(s,\chi)\ne0$ for $\Re s>1/2$, except at $s=1$ for the principal character. The same hypothesis supports both the character estimate and the bound for large moduli.

The intermediate calculation raises two questions. Does the search include every possible counterexample? Are the numerical bounds used to exclude candidates valid? The formal proof supplies both sets of bounds, including the checks on all $657$ rows. For large moduli we apply the imported Lean proof of the subgroup theorem \cite{llslean} to the given proper subgroup. This preserves coprimality with the original modulus.

Write $E=\{3,4,6,24\}$. For every integer $m\ge3$, the combined theorem gives
\[
 R(m)\ge32/25\iff m\in E,\qquad R(m)\ne32/25,\qquad
 m\notin E\implies R(m)<R(24).
\]
The calculation in Section~1 gives the four values and orders them. The last inequality explains why that short calculation determines the first four places among \emph{all} moduli.

The Lean 4.35.0 kernel and Con-Ron each accepted the same export, including the proof terms for the analytic estimates and the finite calculation. The axiom audit reports only propositional extensionality, classical choice and quotient soundness. The nonvanishing hypothesis remains explicit in the theorem. Appendix~\ref{interface} relates the formal definitions to those in Section~1.

\section*{Statements and Declarations}
\noindent\textbf{Data and code availability.} The supplement contains the numerical procedures, formal statements, verification records and instructions for replay. The accompanying archive \texttt{Sharp435-Global-Proof.zip} supplies the complete compressed proof export.

\smallskip\noindent\textbf{Author contribution and assistance.} Justin Candler directed the research. Uriel (OpenAI ChatGPT) contributed to the mathematical derivations, programming, calculations, literature review and writing. Neon (Antigravity) and Claude (Anthropic) worked on earlier computational and formal arguments. Gemini (Google) and Claude reviewed earlier material. The computational implementations share authorship. The author is responsible for the claims.

\clearpage
\appendix

\clearpage
\section{The formal interface}\label{interface}
\subtitle{Eligible primes and the cutoff}
For $q\ge3$, Lean represents a unit by an element of $(\mathbb Z/q\mathbb Z)^\times$. The predicate below requires a prime representative $p$ bounded by $y$ and a proof $h$ of coprimality. The map \texttt{unitOfCoprime} uses $h$ to construct the unit. In particular, the order of the quantifiers allows different primes to represent the same unit.

\medskip
\noindent In the namespace \texttt{SharpPrime}, the following is a typeset transcription of the definitions. The supplement gives the kernel's printed expressions.
\begin{align*}
 \mathrm{eligible}(q,y)&=\{u:\exists p\in\mathbb N,\ p\text{ prime},\ p\le y,\
  \exists h:\gcd(p,q)=1,\ \mathrm{unitOfCoprime}(p,h)=u\},\\
 \mathrm{generated}(q,y)&=\mathrm{Subgroup.closure}(\mathrm{eligible}(q,y)).
\end{align*}
For $h_q:3\le q$, \texttt{cutoff\_exists} proves
$\exists y\in\mathbb N,\ 2\le y\land\mathrm{generated}(q,y)=\top$.
Thus the two definitions, with type annotations suppressed, are
\begin{quote}\small\ttfamily
def G (q) (hq) := Nat.find (cutoff\_exists q hq)\\
def normalizedCutoff (q) (hq) := (G q hq : $\mathbb R$) / (log q)\textasciicircum 2
\end{quote}
Here \texttt{Nat.find} selects the least witness. The closure is the subgroup generated by the indicated units, and $\top$ is the entire group. This identifies the two functions with $G(q)$ and $R(q)$ in Section~1.

\subtitle{The nonvanishing premise}
Alp\"oge, with Claude, announced a formal proof whose half-plane statement \cite{alpo} quantifies over every positive modulus $N$, every Dirichlet character $\chi$ modulo $N$ and every $s\in\mathbb C$:
\[
 \Re s>1/2\ \Longrightarrow\ (\chi\ne1\ \lor\ s\ne1)\
 \Longrightarrow\ L(s,\chi)\ne0 .
\]
The original archive targets Lean 4.33.1. In Lean 4.35.0 we copied the statement from the local source adaptation into a fresh namespace. Lean accepted equality with our hypothesis by reflexivity and derived the classification from the copied premise. The test in \texttt{Interface.lean} assumes a witness. It neither imports the announced proof nor verifies a port of its dependencies. Supplying a checked witness in the same environment would discharge the sole analytic hypothesis of all three conclusions. Our export retains that hypothesis.

\subtitle{Independent checking}
A proof export lists the declarations on which the theorem depends, including their proof terms. A checker can therefore reconstruct the proof without rerunning the tactics that produced it. Con-Ron, a Rust implementation of the Con-Leche algorithm \cite{ron}, accepted the export in verified mode. Lean's own checker independently read the same file into an empty environment, replayed the declarations and passed its final checks on quotient operations.

Both checkers verify the implication from nonvanishing to the three conclusions. To assess its mathematical interpretation, the reader can compare the generating subgroup and the cutoff defined above with their counterparts in Section~1. The supplement identifies the exact file by its SHA-256 digest and gives the commands needed to repeat the checks.
\end{document}